\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype}
\usepackage[margin=28mm,top=26mm,bottom=25mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{163849}
\definecolor{link}{HTML}{00645D}
\hypersetup{colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
pdftitle={Weighted pinned distances and the defect of planar distance-count spectra},
pdfauthor={Idriss Olivier Bado}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\subhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace\ignorespaces}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\,#1}}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf1}
\newcommand{\I}{\mathcal I}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\dd}{\,\mathrm d}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Weighted pinned distances and the defect\\[4pt]
of planar distance-count spectra\par}
\medskip
{\large Idriss Olivier Bado\par}
\smallskip
{\small 3 January 2027}
\end{center}
\begin{abstract}
For an $n$-point set in the Euclidean plane, count the different positive
distances seen from each of its points. Let $g(n)$ be the largest possible
number of distinct counts, and put $h(n)=n-1-g(n)$. We give an argument
that, for some absolute constant $C$ and all sufficiently large $n$,
\[
 h(n)\ge n\exp\!\left(-C\,\frac{\log n}{\log\log n}\right).
\]
In particular the logarithmic exponent of $h(n)$ is one. The main estimate
bounds the sum of the reciprocals of the counts below $n^{1-\varepsilon}$,
uniformly in $n$ for fixed $\varepsilon>0$. Its proof uses a weighted
version of the arithmetic argument for weak pinned distances, with an
extremal functional that penalizes the loss of a distance class.
An independent incidence argument determines the order of the $m$th
smallest distinct count for $2\le m\le\sqrt{n/\log(2n)}$.
\end{abstract}
\noindent{\small\textbf{Keywords.} Pinned distances, planar point sets, polynomial partitioning,
product formula, Erd\H{o}s problem 653. \quad\textbf{MSC 2020.} 52C10, 05D99.}

\section{Introduction}\label{sec:intro}
Let $P$ be a set of $n\ge2$ distinct points of $\R^2$. For any $x\in\R^2$ define
\[
 R_P(x)=\bigl|\{\|x-y\|:y\in P,\ y\ne x\}\bigr|.
\]
The spectrum of these counts, its size and its defect are
\[
 \mathcal S(P)=\{R_P(x):x\in P\},\qquad
 d(P)=|\mathcal S(P)|,\qquad h(P)=n-1-d(P).
\]
Thus $h(P)$ counts the integers between $1$ and $n-1$ that do not occur.
We write $g(n)=\max_{|P|=n}d(P)$ and $h(n)=\min_{|P|=n}h(P)$.

Erd\H{o}s problem 653 \cite{Bloom} asks whether $g(n)/n\to 1$.
A construction submitted under the name \emph{gus} gives an affirmative
answer in Lean \cite{G,R}. Counting the zero distance would translate the
whole spectrum by one and leave its cardinality unchanged. That result
implies $h(n)=o(n)$. The size of this sublinear term is the subject of
the present paper.

\begin{theorem}\label{thm:main}
There are absolute constants $C>0$ and $n_0$ such that
\begin{equation}\label{eq:main}
 h(n)\ge n\exp\!\left(-C\frac{\log n}{\log\log n}\right)
 \qquad(n\ge n_0).
\end{equation}
In particular $\displaystyle\lim_{n\to\infty}\frac{\log h(n)}{\log n}=1$.
\end{theorem}

The limit follows from \eqref{eq:main} and $h(n)\le n$. It does not require
the construction in \cite{G}. Together the two bounds say that $h(n)/n$
tends to zero more slowly than any fixed negative power of $n$.
Neither gives an asymptotic equivalent for the defect.

\subsection{Reciprocal weights}
For an integer $r$, set $M_P(r)=|\{x\in P:R_P(x)\le r\}|$. Then
\begin{equation}\label{eq:missing}
 h(P)\ge r-M_P(r) \qquad(1\le r\le n-1).
\end{equation}
Even $M_P(r)\le 2r$ gives no information through this inequality.
The reciprocal sum
\[
 H_P(r)=\sum_{\substack{x\in P\\ R_P(x)\le r}}\frac{1}{R_P(x)}
\]
keeps track of all smaller thresholds at once. If $n-1\ge r>h(P)$, deleting
the $h(P)$ largest summands from the harmonic sum gives
\begin{equation}\label{eq:harm}
 H_P(r)\ge\sum_{j=h(P)+1}^{r}\frac1j
       \ge\log\frac{r+1}{h(P)+1}.
\end{equation}
This observation explains the choice of pin weights in Section~\ref{sec:reduction}.

\begin{theorem}\label{thm:rec}
For each $0<\varepsilon<1$ there is a constant $C_\varepsilon$ such that
$H_P(\lfloor n^{1-\varepsilon}\rfloor)\le C_\varepsilon$ for all $P$.
More precisely, for some absolute $C_0,C_1$, if
$\varepsilon^2\log n\ge C_0$, then
\[
 H_P(\lfloor n^{1-\varepsilon}\rfloor)\le \exp(C_1/\varepsilon).
\]
\end{theorem}

\subsection{Relation to earlier work}
The centred-circle approach in \cite{Z,B} examines points with small counts.
In particular \cite{B} gives $h(n)\gg_\varepsilon n^{\theta_*-\varepsilon}$
with $\theta_*=(134-39e)/(162-47e)=0.8173595896\ldots$.
Section~\ref{sec:geom} adapts Wan's method for isosceles triples \cite{W}
to give an independent bound $h(n)\gg n^{5/6}(\log(2n))^{-1/6}$.
The geometric estimate is useful for individual ordered values, as the
construction in Section~\ref{sec:sharp} shows.

The weak pinned planar distance theorem of OpenAI \cite{OAI} gives, for
fixed $\varepsilon>0$, only $o(n)$ exceptional pins below
$n^{1-\varepsilon}$. Its conclusion alone permits more exceptional pins
than there are integers in this range. We use its proof, in particular
the product formula, the treatment of small cells and the two alternatives
for the overlap integral. We give the details because the pin and target
distributions here may be very different. Our argument introduces reciprocal
weighting, a two-parameter optimization, an integrated bound for the loss
under restriction and a variance calculation for unequal atoms. A direct
degeneration of fractional linear maps simplifies the last compactness argument.

All logarithms are natural. Implicit constants are absolute unless
otherwise indicated. All $o(1)$ terms in a proof by contradiction refer
to its chosen sequence.

\section{The weighted estimate and the defect}\label{sec:reduction}
Let $X,Y\subset\R^2$ be finite, nonempty and disjoint, with $|Y|=N$.
The pins $X$ carry a probability $\beta$, and the sites $Y$ carry the
uniform probability. For $x\in X$, $y\in Y$ put
\[
 k_Y(x,y)=|\{z\in Y:\|x-z\|=\|x-y\|\}|.
\]
A fibre is one such set of sites, together with its specified pin.
Zero-weight pins may always be removed.

\begin{theorem}[Weighted large fibres]\label{thm:weighted}
Suppose $1\le V\le U\le\log N$. If at least half of the product
measure of $X\times Y$ consists of pairs satisfying
\begin{equation}\label{eq:eligible}
 k_Y(x,y)\ge e^U,\qquad
 k_Y(x,y)\ge e^V N\beta(x),
\end{equation}
then $UV\le C\log N$ for an absolute $C$.
\end{theorem}

The first inequality ensures many sites in each retained fibre. The second
prevents a single pin from accounting for the mass of a whole small cell.
There is no upper bound on $|X|$. We first prove the consequences and then
give the proof of Theorem~\ref{thm:weighted} in
Sections~\ref{sec:score}--\ref{sec:compact}.

\begin{lemma}\label{lem:h}
Suppose $1\le r<n$, $U=\log(n/(8r))\ge1$ and $H=H_P(r)\ge 12e$.
Then
\begin{equation}\label{eq:bridge}
 U\min\{U,\log(H/12)\}\le C\log n .
\end{equation}
\end{lemma}
\begin{proof}
Select $\lfloor n/2\rfloor$ points carrying the largest weights
$\ind_{\{R_P(x)\le r\}}/R_P(x)$. Take the positive-weight points of
this selection as $X$ and the complement of the entire selection as $Y$.
Then $N=|Y|\ge n/2$ and $H'=\sum_{x\in X}1/R_P(x)\ge H/3$.
Let $\beta(x)=1/(H'R_P(x))$ and $V=\min\{U,\log(H/12)\}$.
At each pin there are at most $R_P(x)$ fibres. The proportion of sites
in fibres smaller than $e^U$ is at most $r e^U/N\le1/4$. Those smaller
than $e^V N\beta(x)$ account for at most $e^V/H'\le1/4$. Hence
Theorem~\ref{thm:weighted} applies. Its bound implies \eqref{eq:bridge}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rec}]
Take $r=\lfloor n^{1-\varepsilon}\rfloor$. If $\varepsilon^2\log n$
is sufficiently large then $U\ge(\varepsilon/2)\log n$ and
$U^2>C\log n$, with $C$ as in \eqref{eq:bridge}. For $H\ge12e$ the
minimum must therefore be $\log(H/12)$, which is at most $2C/\varepsilon$.
Increase the constant for $H<12e$. For fixed $\varepsilon$ the excluded
range contains only finitely many $n$, for which $H\le n$ suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $D=\log(n/(h(P)+1))$. We can suppose $D$ exceeds a sufficiently large
absolute constant. Set $r=\lfloor n e^{-D/2}\rfloor$. Then $r>h(P)$ and
\eqref{eq:harm} gives $H_P(r)\ge D/2$. Also $\log(n/(8r))\ge D/2-\log8$.
For large $D$ the first factor in \eqref{eq:bridge} is at least $D/3$
and the second at least $\tfrac12\log D$. Thus $D\log D\ll\log n$.
If $D\le\sqrt{\log n}$ the desired bound on $D$ is immediate. Otherwise
$\log D\ge\tfrac12\log\log n$, so again $D\ll\log n/\log\log n$.
Exponentiating and absorbing the subtraction of one into the constant
gives \eqref{eq:main} uniformly in $P$.
\end{proof}

\begin{corollary}[Ordered counts]\label{cor:quantile}
Write $R_{(j)}$ for the $j$th count in increasing order with repetitions.
For every fixed $0<\delta\le1$ and all large $n$,
\[
 R_{(\lceil\delta n\rceil)}\ge n\exp(-C_\delta\sqrt{\log n}).
\]
\end{corollary}
\begin{proof}
Put $r=R_{(\lceil\delta n\rceil)}$ and $B=\log(n/r)$.
Then $H_P(r)\ge\delta e^B$. If $B$ exceeds a sufficiently large constant
depending on $\delta$, both factors on the left of \eqref{eq:bridge}
are at least $B/2$. This proves the bound.
\end{proof}

\subhead{Outline of the proof of Theorem~\ref{thm:weighted}}
In a putative counterexample we exploit two inequalities. Every retained
fibre contains many points, and its fraction of the sites is large
compared with the weight of its pin. We use the first fact to gain
an amount of order $U/\log N$ whenever we restrict to a sufficiently
small set. The second allows us to keep the average loss from
recomputing weights and fibre sizes of order $1/V$ after normalization. This comparison
is the source of the product $UV$ in the theorem.

To make the comparison, we partition the two algebraic coordinates at
each place of a number field. The product formula forces the average
overlap of the retained pairs to be at least that of independent
points, up to a small error. The gain under restriction then leaves
little overlap in small cells. A variance identity shows that the sites
on a typical fibre and the pins over a typical site have nearly the same
cell masses as the reference measure, in an integrated sense. If the
overlap grows without bound, this is inconsistent with distances on
the partition trees. If it stays bounded, a limiting fractional linear
map forces a nonatomic measure to concentrate at a point.

\section{An extremal problem with variable weights}\label{sec:score}
Assume that Theorem~\ref{thm:weighted} fails. Along a sequence of
counterexamples we have
\begin{equation}\label{eq:regime}
 V\longrightarrow\infty,\qquad
 \xi=U/\log N\le1,\qquad V\xi\longrightarrow\infty .
\end{equation}
The first conclusion follows from $UV/\log N\le V$.
The parameters $N,U,V$ stay fixed during each optimization.

\subsection{A score for a fibre}
Allow $1\le t\le N$ sites and at most the original number of pins.
Keep the sets disjoint and use an arbitrary probability $\beta_0$ on the pins.
At a pin of weight $a>0$, give every member of a fibre of size $k$ the score
\begin{equation}\label{eq:score}
 \phi_t(k,a)=\left[1-\frac2U(U-\log k)_+
                 -\frac2V\left(V-\log\frac{k}{ta}\right)_+\right]_+ ,
 \qquad z_+=\max(z,0).
\end{equation}
For the current site set $Y$ let $\phi_{xy}=\phi_t(k_Y(x,y),\beta_0(x))$.
Maximize the functional
\begin{equation}\label{eq:opt}
 d+\frac18\frac{\log(N/t)}{\log N},
 \qquad d=\sum_{x,y}\frac{\beta_0(x)}{t}\phi_{xy}.
\end{equation}
There are only finitely many realizable patterns of equal distances at
these sizes. On the probability simplex the products
$a\phi_t(k,a)$ extend continuously by zero at $a=0$. Hence a maximum
exists, and we drop zero-weight pins. It can be realized with real
algebraic coordinates. Indeed distinctness, equality and inequality of
squared distances are finite polynomial conditions over $\mathbb Q$,
so transfer for real closed fields applies \cite{RCF}. The weights need
not be algebraic.

The original configuration gives a score average of at least $1/2$.
At a maximizer $d\ge3/8$. Call a fibre active if its score is positive.
By \eqref{eq:score}, on every active fibre
\begin{equation}\label{eq:active}
 k>e^{U/2},\qquad k>e^{V/2}t\beta_0(x).
\end{equation}
In particular $t>e^{U/2}$. A configuration with $t'$ sites obtained by
restricting both sets and normalizing the pin weights has recomputed
average $d'$ satisfying
\begin{equation}\label{eq:restrict}
 d'\le d-\frac{\log(t/t')}{8\log N}.
\end{equation}
The gain when $t'$ is small will offset the losses from cutting fibres.

\begin{lemma}\label{lem:deletion}
At the maximizer every row average $d_x=t^{-1}\sum_y\phi_{xy}$ is
at least $d-2/V$, and every column average
$d_y=\sum_x\beta_0(x)\phi_{xy}$ is at least $d-4/V$.
\end{lemma}
\begin{proof}
There are at least two pins, since a pin of weight one cannot be active.
Deleting a pin of weight $a$ rescales the remaining weights by $1/(1-a)$.
Each remaining score decreases by at most $2\log(1/(1-a))/V$.
By maximality,
\[
 d\ge\frac{d-a d_x}{1-a}-\frac2V\log\frac1{1-a}.
\]
Use $(1-a)\log(1/(1-a))\le a$.

Delete a site $y$. At a given pin only the fibre containing $y$ can
lose score, since lowering $t$ helps the second term of \eqref{eq:score}.
For an original size $k\ge2$ its total loss on the other members is at most
$(2/U+2/V)(k-1)\log(k/(k-1))\le4/V$. For $k=1$ there are no other
members. Thus $(td-d_y-4/V)/(t-1)\le d$ by \eqref{eq:restrict}.
\end{proof}

\subsection{Removal of large atoms}
Every pin is active somewhere for large $V$, so $\beta_0(x)<e^{-V/2}$.
We need an atom bound in terms of $U$ as well. A pin with
$\beta_0(x)>t^{-1/4}$ has fewer than $t^{1/4}$ active circles by
\eqref{eq:active}. Its active sites number at least $t/4$ by
Lemma~\ref{lem:deletion}. Two such pins share at most $2\sqrt t$ active
sites, by intersecting their circles. Five such pins would cover at least
$5t/4-20\sqrt t>t$ sites for large $t$. Remove them all, losing mass
$O(e^{-V/2})$, and write $X$ for the remaining pins, $b_0=\beta_0(X)$
and $\beta=\beta_0|_X/b_0$. We keep the original scores $\phi_{xy}$.

On $Z=X\cup Y$ define the probability $\alpha=(\beta+\sigma)/2$,
where $\sigma$ is uniform on $Y$. Write $\pi$ for the restriction of
$\alpha\otimes\alpha$ to ordered pairs of different points, without
renormalization. For $C\subset Z$ write
\[
 \pi_C=\pi(C\times C)=\alpha(C)^2-\sum_{z\in C}\alpha(z)^2 .
\]
The laws needed below are
\[
 q(x,y)=\frac{\beta_0(x)\phi_{xy}}{t d_0},\quad
 d_0=\sum_{X\times Y}\frac{\beta_0(x)}{t}\phi_{xy}=d+O(e^{-V/2}),
 \qquad q^0(x,y)=\frac{\beta_0(x)}t\ind_{\{\phi_{xy}>0\}} .
\]
Both vanish outside $X\times Y$. The first is a probability and the
second has mass at most one. For a fibre $e=(x_e,F_e)$ with $k_e=|F_e|$,
let $\mu_e$ be uniform on $F_e$. Write $\E_e$ and $\E_e^0$ for sums
weighted by the respective total masses of $e$ under $q$ and $q^0$.
Let $\rho_y$ be the conditional pin law under $q$ at site $y$.
Then
\begin{align}
 q,q^0&\ll\pi,\qquad
 (q_X+q_Y)/2\ge (1-O(1/V))\alpha,\label{eq:dom}\\
 \|\alpha\|_\infty,\ \sup_e\|\mu_e\|_\infty,\
 \sup_y\|\rho_y\|_\infty&\le \Delta,\qquad
 \Delta=C_*e^{-U/8}.\label{eq:atom}
\end{align}
Here $q_X,q_Y$ denote the marginals, $C_*$ is absolute and only active
fibres occur. Indeed disjointness gives the domination, and deletion of
pins changes any column average by $O(e^{-V/2})$ before normalization.
The marginal bounds now follow from Lemma~\ref{lem:deletion}.
A conditional pin atom is at most a constant times $t^{-1/4}$,
while $\mu_e$ has atoms below $e^{-U/2}$.

\subsection{Restriction to subsets}
For a subset $C$ put $a_C=\alpha(C)$ and $p_e=\mu_e(C)$. Set
\[
 \tau=e^{-U/16},\quad\lambda=e^{-V/4},\qquad
 J(C)=\E_e^0\,\ind_C(x_e)p_e
          \min\{\log(1/p_e),V/4\},
\]
where a summand with $p_e=0$ is zero. Write $q_C=q(C\times C)$.

\begin{lemma}\label{lem:sub}
For some absolute $c>0$ and all $C\subset Z$,
\begin{equation}\label{eq:subset}
 q_C\le \bigl(1-c\xi\ind_{\{a_C\le\tau\}}+O(1/V)\bigr)\pi_C
              +O(1/V)J(C).
\end{equation}
\end{lemma}
\begin{proof}
The part with $p_e<\lambda$ is at most $4J(C)/(Vd_0)$.
For the rest take $X'$ to consist of pins in $C$ having an active
fibre with $p_e\ge\lambda$. If this set is empty we are done.
Put $a=\beta_0(X')$ and $b=\sigma(C\cap Y)$. The restricted sets have
pin weights $\beta_0(x)/a$ and $bt$ sites.
By \eqref{eq:active}, every $x\in X'$ satisfies
$\beta_0(x)\le b e^{-V/4}$, and $bt\ge e^{U/2-V/4}\ge e^{V/4}$.
On $X'\cup(C\cap Y)$ every $\alpha$-atom is therefore $O(be^{-V/4})$,
and the total mass is at least $(a+b)/2$. It follows that
\begin{equation}\label{eq:cellatom}
 ab\le (a+b)^2/4\le(1+O(e^{-V/4}))\pi_C,\qquad b^2\ll\pi_C .
\end{equation}
This comparison does not require control of any other pin in $C$.

On each counted fibre the new size is $p_e k_e$, since the entire
target section $C\cap Y$ was retained. The old score exceeds the
recomputed one by at most
\[
 (2/U+2/V)\log(1/p_e)+(2/V)\log_+(b/a),
 \qquad \log_+ w=\max(0,\log w).
\]
Sum with the original product weights on the retained pairs, then
use nonnegativity to bound the recomputed part by the full restricted
sum. By \eqref{eq:restrict} the result, including the discarded part, is
\[
 d_0 q_C\le ab\left(d-\frac{\log(1/b)}{8\log N}\right)
          +O\!\left(\frac{J(C)+ab\log_+(b/a)}{V}\right).
\]
The bracket is nonnegative, $ab\log_+(b/a)\le b^2$, and if $a_C\le\tau$
then $b\le2\tau$, so $\log(1/b)\ge U/32$ for large $U$.
Now use \eqref{eq:cellatom} and $d_0=d+O(e^{-V/2})$.
\end{proof}

\section{An additive identity for pair overlaps}\label{sec:overlap}
We develop the geometric part of the argument following
\cite[Sections 3--5]{OAI}. We use $\alpha$ to define the mass of a cell
and keep the diagonal out of every pair integral. This is important when
a pin has much larger mass than a site.

\subsection{Arithmetic coordinates and nested partitions}
Take a number field $K\subset\C$ containing the coordinates of $Z$
and $\mathrm i=\sqrt{-1}$. For $z=(u,w)$ use the two injective maps
$z_1=u+\mathrm iw$ and $z_2=u-\mathrm iw$. For $z\ne z'$ the identity
\[
 \|z-z'\|^2=(z_1-z'_1)(z_2-z'_2)
\]
holds in $K$. The images of each coordinate remain distinct under every
embedding, although the two images need no longer be complex conjugates.
Use the usual absolute values at complex places and those extending
$|p|_p=p^{-1}$ at finite places over $p$. Write $\omega_v$ for local
degree divided by $[K:\mathbb Q]$, taking local degree two at infinity.
The product formula \cite{Milne} gives
\[
 \sum_v\omega_v\log|a|_v=0\quad(a\in K^\times),
 \qquad \sum_{v\mid\infty}\omega_v=1 .
\]
At each place define $i_j(z,z')=-\log|z_j-z'_j|_v$, $j=1,2$.
For a fibre $e$ of squared radius $t_e$,
\begin{equation}\label{eq:fibre}
 i_1(x_e,y)+i_2(x_e,y)=h_e,\qquad h_e=-\log|t_e|_v
 \quad(y\in F_e).
\end{equation}

At a finite place set $d_j=i_j$. Then $d_j\ge r$ defines a partition
by the ultrametric inequality, with $d_j(z,z)=+\infty$.
At a complex place use nested square grids in each coordinate. Choose
a uniform rotation and a uniform $\zeta\in[0,\log2)$, and use side lengths
$e^\zeta 2^k$, $k\in\mathbb Z$. Choose the shift uniformly modulo side
$e^\zeta$, reduce it for smaller sides, and for each doubling lift the
shift uniformly to one of the four compatible shifts. Half-open squares
specify membership on boundaries. Let $d_j$ be minus the logarithm
of the smallest side putting the two points in one square, again taking
$+\infty$ on the diagonal. All choices are independent of pair sampling.

For a pair of separation $R$ with displacement $(a,b)$ in grid axes,
the chance of sharing a square of side $l$ given the axes and sizes is
$(1-|a|/l)_+(1-|b|/l)_+$. Thus pairs eventually share a square almost
surely, and no sharing is possible below $R/\sqrt2$. Writing
$\epsilon_j=d_j-i_j$ on distinct pairs, we obtain
\begin{equation}\label{eq:error}
 \Pr(|\epsilon_j|>w)\ll e^{-c_0 w},\qquad
 \E\epsilon_j=\kappa \quad(v\mid\infty)
\end{equation}
with absolute constants. Indeed at the largest side at most $Re^w$ the
separation probability is at most $2\sqrt2 e^{-w}$. The rotation and
the uniform phase of $\log(l/R)$ modulo $\log2$ make the error law
independent of the pair. The errors at finite places vanish.

\subsection{Replacing the cell of mass greater than one half}
At level $r$ let $\Pi_j(r)$ be the partition defined by $d_j\ge r$.
If a cell $G_j(r)$ has mass $>1/2$, call it the giant and replace it
by its complement in $Z$, keeping all other cells and all multiplicities.
Denote this list by $\mathcal C_j(r)$. Let $M_j$ be the supremum of the
levels at which a giant exists. The giant exists on an initial ray by
nesting. Define
\[
 S_j(z)=\int_{r<M_j}\ind_{\{z\notin G_j(r)\}}\dd r,\qquad
 L_j(z,z')=\int_\R\sum_{C\in\mathcal C_j(r)}
       \ind_C(z)\ind_C(z')\dd r\quad(z\ne z').
\]
These integrals are finite. Below the least distinct-pair depth the
giant is all of $Z$, and above the greatest depth only singletons remain.
Expanding the two indicators of a giant in terms of its complement yields
\begin{equation}\label{eq:decomp}
 d_j(z,z')=M_j+L_j(z,z')-S_j(z)-S_j(z').
\end{equation}
Indeed integrate the difference between the indicator of sharing
an original cell and $\ind_{\{r<M_j\}}$. All threshold ties have zero
length.

Write $\av{\cdot}=\sum_v\omega_v\E_{\rm grids}[\cdot]$ and set
\[
 \I(f)=\av{\sum_{j=1}^2\int_\R
                  \sum_{C\in\mathcal C_j(r)} f(C)\dd r}.
\]
We allow $f$ to depend on the place, level and occurrence. For bounded
integrands vanishing on empty cells and singletons this integral is
absolutely convergent. Indeed only finitely many finite places have
a nonunit coordinate difference. Elsewhere at finite places all
distinct-pair depths and $M_j,S_j,L_j$ are zero. At complex places
the range between the extreme pair depths has finite expectation by
\eqref{eq:error} and finiteness of $Z$.

Put $S^*=\av{S_1+S_2}$ and $L^*=\av{L_1+L_2}$. Averaging
\eqref{eq:decomp} and applying the product formula gives
\begin{equation}\label{eq:add}
 L^*(z,z')=b_*+S^*(z)+S^*(z')\quad(z\ne z'),\qquad
 b_*=2\kappa-\av{M_1+M_2}.
\end{equation}
In particular, if $m$ is any finite measure on distinct ordered pairs,
then $\I(m(C\times C))=\sum_{z\ne z'}m(z,z')L^*(z,z')$.
We use the scales
\[
 W_2=\I(\pi_C),\qquad A=\sum_z\alpha(z)S^*(z),\qquad W=W_2+A .
\]
The integral of $a_C$ over just the giant-complement occurrences equals
$A$. By summing \eqref{eq:add} against $\pi$ we find
\begin{equation}\label{eq:average}
 W_2=(1-\|\alpha\|_2^2)b_*+2A-2\sum_z\alpha(z)^2S^*(z).
\end{equation}
Thus $|b_*|\ll W$ and $b_*=W_2-2A+O(\Delta W)$. Equations
\eqref{eq:dom} and \eqref{eq:add}, with $S^*\ge0$, now imply
\begin{equation}\label{eq:lowerq}
 W_2-O(W/V)\le\I(q_C)\ll W_2 .
\end{equation}

\section{Controlling the logarithmic loss}\label{sec:small}
We need more than an estimate at a single fibre fraction. We have to
integrate the cost of recomputing \eqref{eq:score} on every cell. The
following form of the complementary-level argument of \cite[Section 4]{OAI}
will do this.

\begin{lemma}\label{lem:T}
For $0<l<1/2$, $2\Delta\le z\le1$ and $B\ge1$, put
\[
 T(l)=\I\bigl(\E_e^0\ind_C(x_e)p_e\ind_{\{p_e<l\}}\bigr).
\]
Then, for an absolute $c_1>0$,
\begin{equation}\label{eq:T}
 T(l)\ll (l/z^2+l)W_2+z A+l B+e^{-c_1 B}.
\end{equation}
\end{lemma}
\begin{proof}
If $a_C\ge z$ then $\pi_C\ge a_C(a_C-\Delta)\ge z^2/2$ and the
integrand is at most $l$. For giant complements with $a_C<z$, it is
at most $q^0(C\times C)\ll a_C^2\le za_C$. These contributions are
$O(lW_2/z^2)$ and $O(zA)$, respectively.

It remains to consider actual cells of mass below $z$. Fix a place,
realized partitions, a coordinate $j$ and a fibre $e$ with pin $x$.
Write $j'=3-j$, and take $B_v=B$ at complex places and zero elsewhere.
Let $U_r$ be the original cell of $x$ in coordinate $j$ at level $r$.
Keep only levels where $U_r$ is not a giant, has mass $<z$, and
$p=\mu_e(U_r)<l$. In coordinate $j'$ let $V_-,V_+$ be the cells of
$x$ at levels $h_e-r-B_v,h_e-r+B_v$, respectively. Then $V_+\subseteq V_-$.
Use the two errors
\[
 E_-=\mu_e(Z\setminus(U_r\cup V_-)),\qquad
 E_+=\mu_e(U_r\cap V_+).
\]
For a fixed $y\in F_e$ the length of levels contributing to the first
error is $(h_e-B_v-d_j(x,y)-d_{j'}(x,y))_+$, and to the second is
$(d_j(x,y)+d_{j'}(x,y)-h_e-B_v)_+$. By \eqref{eq:fibre} their sum
is $(|\epsilon_j+\epsilon_{j'}|-B_v)_+$. Thus the integrated errors,
averaged over fibres, places and grids, are $O(e^{-c_1 B})$ by
\eqref{eq:error}. We may now estimate the three possibilities for $V_\pm$.

If $V_-$ is not a giant, then $\mu_e(V_-)+E_-\ge1-p>1/2$. Hence
$p\le 2l(\mu_e(V_-)+E_-)$. The substitution $r'=h_e-r-B_v$
bounds the main contribution by $2l\I(q^0(C\times C))\ll lW_2$,
because the pin lies in the actual cell $V_-$.

If $V_-$ is a giant and $V_+$ is not, the two levels straddle the end
of the initial ray on which $x$ belongs to a giant. The length is at
most $2B_v$ and the integrand at most $l$.

If $V_+$ is a giant, write $p=E_++\mu_e(U_r\setminus V_+)$ and change
levels to $r'=h_e-r+B_v$. For each fixed site $y$ the union of the
original $j$-cells containing $y$ of mass $<z$ has mass $<z$ by nesting
and finiteness. All contributing pins lie in this union, even though
the inverse change of level depends on the fibre. At the new level the
site is outside $G_{j'}(r')$. Since $q^0\ll\alpha\otimes\alpha$ and each
pair belongs to just one fibre, the sum at that level is
$O(z\,\alpha(Z\setminus G_{j'}(r')))$. Integration gives $O(zA)$.
The substitutions have absolute Jacobian one and are performed before
summing over fibres. This proves \eqref{eq:T}.
\end{proof}

\begin{proposition}\label{prop:small}
We have $\I(J)\ll W+1$ and
\begin{equation}\label{eq:small}
 W_{\rm sm}:=\I(\pi_C\ind_{\{a_C\le\tau\}})=o(W+1).
\end{equation}
\end{proposition}
\begin{proof}
The layer-cake identity gives $\I(J)=\int_0^{V/4}T(e^{-s})\dd s$,
extending $T$ by the same definition to $l\le1$. Up to $s=\log2$
use $T(e^{-s})\ll W_2$. For larger $s$ use $z=e^{-s/3}$ and $B=1+s$.
Here $z\ge e^{-V/12}\ge2\Delta$ for large $V$ by \eqref{eq:atom}.
The right side of \eqref{eq:T} is then
$O(e^{-s/3}W+(1+s)e^{-s}+e^{-c_1s})$, which is integrable with the
claimed bound. Combining \eqref{eq:subset} and \eqref{eq:lowerq} gives
$c\xi W_{\rm sm}\ll(W+1)/V$. Apply \eqref{eq:regime}.
\end{proof}

\section{Variance for nonuniform measures}\label{sec:variance}
Consider a random probability $\nu$ on $Z$, sampled independently of
places and grids, with $\|\nu\|_\infty\le\Delta$ and $\E\nu\ll\alpha$.
We use this for $\nu=\mu_e$ under the fibre weights of $q$, and for
$\nu=\rho_y$ under $q_Y$. Their means are $q_Y$ and $q_X$, respectively.
For a cell write $p=\nu(C)$ and $a=a_C$.

\begin{lemma}\label{lem:var}
For either family,
\begin{equation}\label{eq:var}
 \I\left(\E\left[
 (p-a)^2\ind_{\{a>\tau\}}+
 p^2\ind_{\{a\le\tau,\ p\ge2\Delta\}}\right]\right)=o(W+1).
\end{equation}
\end{lemma}
\begin{proof}
Let $f_z=\nu(z)-\alpha(z)$ and
$D_\nu(C)=\sum_{z\ne z'\in C} f_z f_{z'}$, with both labels in $C$.
As $\sum_z f_z=0$, \eqref{eq:add} implies
\[
 \I(D_\nu)=\sum_{z\ne z'} f_z f_{z'} L^*(z,z')
          =-\sum_z f_z^2(b_*+2S^*(z)).
\]
The last expression uses only the algebraic formula for distinct
labels. It assigns no overlap to a diagonal pair. Since
$\E f_z^2\ll\Delta\alpha(z)$, we have $|\I(\E D_\nu)|\ll\Delta W$.

For $a>\tau$, the identity
$D_\nu(C)=(p-a)^2-\sum_{z\in C}f_z^2$ gives
\[
 \E D_\nu(C)\ge \E(p-a)^2-O(\Delta a)
              \ge\E(p-a)^2-O((\Delta/\tau)\pi_C).
\]
For $a\le\tau$, the off-diagonal product of $\nu$ with itself on $C$
is at least $p(p-\Delta)$ and is always nonnegative. The expectation
of each mixed product on distinct pairs is $O(\pi_C)$. Thus
\[
 \E D_\nu(C)\ge\tfrac12\E[p^2\ind_{\{p\ge2\Delta\}}]-O(\pi_C).
\]
In particular both variance terms vanish on a singleton. Integrate
and use $\Delta/\tau\to0$ and \eqref{eq:small}. All signed integrals
above are finite sums of integrals over distinct pairs.
\end{proof}

\section{Excluding unbounded overlap}\label{sec:trees}
Pass first to a subsequence along which $W\to\infty$. We adapt the
tree argument of \cite[Section 6]{OAI}. Its key input in our setting
is \eqref{eq:var} for two different families of probability measures.

\subsection{Positive mass at intermediate scales}
We show first that $W_2\gg W$. For each fixed label $z$,
nonnegativity and \eqref{eq:add} give
\[
 0\le\sum_{z'\ne z}\alpha(z')L^*(z,z')
 =(1-\alpha(z))b_*+(1-2\alpha(z))S^*(z)+A .
\]
Using \eqref{eq:average} gives $S^*(z)\ge A-O(W_2+\Delta W)$.
At a fixed place and grid put $S=S_1+S_2$ and $L=L_1+L_2$.
Choose a fibre with its $q$-weight and then independent $Y_1,Y_2$
distributed according to $\mu_e$. For $y\in F_e$,
\[
 S(y)= M_1+M_2-S(x_e)-h_e+L(x_e,y)
          -\epsilon_1(x_e,y)-\epsilon_2(x_e,y)
\]
by \eqref{eq:decomp} and \eqref{eq:fibre}. Subtract this relation for the
two sites. Equations \eqref{eq:error} and \eqref{eq:lowerq} bound
$\av{\E|S(Y_1)-S(Y_2)|}$ by $O(W_2+1)$. Hence
\begin{equation}\label{eq:min}
 \av{\E\min(S(Y_1),S(Y_2))}\ge A-O(W_2+\Delta W+1).
\end{equation}

On the other hand the minimum of two sums of two nonnegative terms
is bounded by the sum of the four pairwise minima. Conditional on the
fibre, the expectation of each such minimum is the integral of the
product of its two tail probabilities. For $s>0$ the event $S_j(y)>s$
is membership in $Z\setminus G_j(M_j-s)$ up to endpoints, by nesting.
Using $2ab\le a^2+b^2$ bounds the left side of \eqref{eq:min} by
twice the integral of $\E_e\mu_e(C)^2$ over giant complements.
For $a_C>\tau$ use $p^2\le 2(p-a_C)^2+2a_C^2$ and $a_C^2\le2\pi_C$.
For smaller cells use \eqref{eq:var} if $p\ge2\Delta$, and
$p^2\le2\Delta p$ otherwise. The last contribution is $O(\Delta A)$
since $\E_e\mu_e=q_Y\ll\alpha$. Thus $A\ll W_2+o(W)+1$, proving the claim.

For fixed small $\delta>0$, in cells with $a_C\le\delta$ split the
fibre mass at $p_e=2\delta$. The part below it is $O(T(2\delta))$
because $q\ll q^0$. The rest is $o_\delta(W)$ by \eqref{eq:var},
using $p_e-a_C\ge p_e/2$ when $a_C>\tau$. Taking
$z=(2\delta)^{1/3}$, $B=1$ in \eqref{eq:T} gives
\[
 \I(q_C\ind_{\{a_C\le\delta\}})\ll
       \delta^{1/3}W+o_\delta(W)+O(1).
\]
By \eqref{eq:lowerq}, fix $\delta\in(0,1/4)$ small enough that
$\I(\ind_{\{a_C>\delta\}})\gg W$. We also have
$\I(\ind_{\{a_C\ge\delta/4\}})\ll_\delta W$ by comparison with $\pi_C$.

\subsection{A distance from nested cuts}
Take a symmetric Lipschitz function $w$ on $[0,1]$ with values in
$[0,1]$, equal to one on $[\delta,1-\delta]$ and zero outside
$(\delta/2,1-\delta/2)$. Symmetry means $w(1-s)=w(s)$.
Return to the original cells $B\in\Pi_j(r)$ and set
\[
 \ell_j=\int_\R\sum_B w(\alpha(B))\dd r,\qquad
 D_j^\nu(z,z')=\int_\R\sum_B
 |\ind_B(z)-\ind_B(z')|\,w(\nu(B))\dd r .
\]
We allow a root $*$ with indicator zero in every cell. The initial
whole set and the final singletons have zero weight for the measures
under consideration. By symmetry and the preceding mass bounds,
\begin{equation}\label{eq:length}
 W\ll\av{\ell_1+\ell_2}\ll_\delta W .
\end{equation}
For both families of Lemma~\ref{lem:var} we have
\begin{equation}\label{eq:cut}
 \av{\E\sum_{j=1}^2\int_\R\sum_B
 \bigl(|w(\nu(B))-w(\alpha(B))|
       +w(\alpha(B))|\nu(B)-\alpha(B)|\bigr)\dd r}=o(W).
\end{equation}
Indeed the integrand is invariant under complementation. On transformed
cells of mass at least $\delta/4$ use Lipschitz continuity and
Cauchy--Schwarz with \eqref{eq:var} and the $O_\delta(W)$ length bound.
Below $\delta/4$ a nonzero term requires $p>\delta/2$ and is bounded
by a constant depending on $\delta$ times the relevant variance
integrand in \eqref{eq:var}.

For distinct $x,y$, nesting and symmetry give
\begin{align}
 D_j^\nu(x,y)
 &=\int_\R w\bigl(\nu\{z:d_j(y,z)-d_j(x,z)\ge s\}\bigr)\dd s,
 \label{eq:projection}\\
 D_j^\nu(*,y)
 &=\int_\R w\bigl(\nu\{z:d_j(y,z)\ge s\}\bigr)\dd s.\notag
\end{align}
For $s>0$ the first event is the cell of $y$ at depth $d_j(x,y)+s$.
For $s<0$ its complement is the cell of $x$ at depth $d_j(x,y)-s$,
apart from threshold ties. This proves the first identity. The second
follows directly from the root convention.

\subsection{The fibre identity on the trees}
For $x=x_e$ and $z,y\in F_e$ write $j'=3-j$. In algebraic coordinates
$z_{j'}=x_{j'}+t_e/(z_j-x_j)$. Subtracting the formula for $y$ gives,
when $z\ne y$,
\[
 i_{j'}(y,z)=i_j(y,z)-i_j(x,z)+h_e-i_j(x,y).
\]
Replace the first three depths by their grid depths. The discrepancy
is bounded by the sum of the absolute values of the corresponding
three grid errors. At $z=y$ both compared quantities are $+\infty$,
so their indicators agree at every finite threshold. The point $x$
has zero fibre mass. For two finite numbers the integral of the absolute
difference of their threshold indicators is their absolute difference.
Apply this identity under $\mu_e$, use the Lipschitz bound for $w$,
and translate the integration variable by the constant $h_e-i_j(x,y)$
in \eqref{eq:projection}. Equation~\eqref{eq:error} yields
\[
 \av{\E_q|D_j^{\mu_e}(x,y)-D_{j'}^{\mu_e}(*,y)|}=O_\delta(1).
\]
Changing the weights of the cuts costs at most the first sum in
\eqref{eq:cut}, uniformly in the endpoints. With $D_j=D_j^\alpha$
this proves
\begin{equation}\label{eq:tree}
 \av{\E_q|D_j(x,y)-D_{j'}(*,y)|}=o(W).
\end{equation}

\subsection{Independent points on the tree}
The distinct nested cells form a finite tree rooted at $Z$, with each
proper cell attached to its smallest strict ancestor. The edge above
$B$ has length equal to the integral of $w(\alpha(B))$ over levels
where $B$ occurs. The total length is $\ell_j$ and the path distance
is $D_j$. For a leaf law $\nu$ the least expected transport cost to
$\alpha$ is
\[
 {\cal T}_j(\nu,\alpha)=
 \int_\R\sum_{B\in\Pi_j(r)}w(\alpha(B))|\nu(B)-\alpha(B)|\dd r .
\]
Each edge must carry at least the absolute mass imbalance below it.
Matching surpluses to deficits successively from the leaves to the
root attains that cost on all edges at once. By \eqref{eq:cut}
and $q_Y=\E_e\mu_e$,
\[
 \av{\E_{q_Y}{\cal T}_j(\rho_y,\alpha)+{\cal T}_j(q_Y,\alpha)}=o(W).
\]
Given $y$ distributed as $q_Y$, draw two independent pins from $\rho_y$.
The expected absolute difference of their distances to $y$ is at most
twice the error in \eqref{eq:tree} before averaging over places.
Couple the two pins independently to $\alpha$ conditional on $y$.
Their new joint law is $\alpha^{\otimes2}$ independently of $y$.
Then couple $y$ to $\alpha$ independently of the new pins. By the
triangle inequality the additional cost is at most twice the sum of
the two transport terms above. Thus
\begin{equation}\label{eq:iid}
 \av{\E_{x,x',y\ {\rm iid}\ \alpha}|D_j(x,y)-D_j(x',y)|}=o(W).
\end{equation}

For completeness, on any such tree of positive total length $\ell$,
every positive edge separates two masses at least $\delta/2$. For every
fixed $y$, $\E_x D_j(x,y)\ge\delta\ell/2$ and all distances are at most
$\ell$. Hence $D_j(x,y)\ge\delta\ell/4$ with conditional probability
at least $\delta/4$. Traverse each edge twice in a closed tour and split
the tour into at most $\lceil16/\delta\rceil+1$ intervals of length
at most $\delta\ell/8$. Assigning each vertex to one visit partitions
the vertices into sets of diameter at most $\delta\ell/8$. Two independent
points $x',y$ lie in the same set with probability at least
$1/(\lceil16/\delta\rceil+1)$. Conditioning on $y$ shows that the far
and near events occur together with probability bounded below in terms
of $\delta$. Thus the expectation in \eqref{eq:iid} is at least
$c_\delta\ell_j$ for each realized tree, including the case of zero length.
Summing over $j$ contradicts \eqref{eq:length}.

\section{Bounded overlap and a limiting fractional linear map}\label{sec:compact}
We now treat a subsequence with $W=O(1)$. The complex embeddings may
vary with the configuration. The method of \cite[Section 7]{OAI}
selects one embedding for each member of the sequence.

\subsection{Normalization}
For a complex place $v$, let $T_v$ be its contribution to $W$ before
multiplication by $\omega_v$ and let $B_v$ be the analogous contribution
to the sum of the two left sides of \eqref{eq:var}. The weighted mean
of $T_v$ over complex places is bounded and that of $B_v$ tends to zero.
Since these weights sum to one, Markov's inequality gives a place with
$T_v=O(1)$ and $B_v=o(1)$. We work at these places for the rest of the proof.

Normalize the off-diagonal law by $\widehat\pi=\pi/(1-\|\alpha\|_2^2)$
and put $m_j=\E_{\widehat\pi} i_j$. From \eqref{eq:decomp} and
\eqref{eq:error} we have
$\E_{\rm grids}\E_{\widehat\pi}|i_j-M_j|=O(1)$, since the marginals
of $\widehat\pi$ are at most $2\alpha$. Consequently
$\E_{\widehat\pi}|i_j-m_j|=O(1)$. For $U_j(z)=e^{m_j}z_j+b_j$, with
translations still to be chosen, this means
\begin{equation}\label{eq:log}
 \E_{\widehat\pi}\bigl|\log|U_j(z)-U_j(z')|\bigr|\le C .
\end{equation}
Write $\alpha_j=(U_j)_*\alpha$. Two independent $\alpha_j$-points
are more than $R>1$ apart with probability at most $C/\log R$.
Choose $R_0$ large enough that this is below $1/2$. By averaging,
choose $b_j$ so the disk about zero of radius $R_0$ has mass at least
$1/2$. Comparing that disk with the region $|z|>R$ and using
\eqref{eq:log} again for close pairs gives
\begin{equation}\label{eq:balls}
 \alpha_j\{|z|>R\}\le\frac{2C}{\log(R/2)},\qquad
 \alpha_j(B(z_0,r))^2\le\Delta+\frac{C}{\log(1/(2r))}
\end{equation}
for $R>2R_0$ and $0<r<1/2$. Here the independent diagonal mass is
at most $\|\alpha\|_\infty\le\Delta$.

On the compact Riemann sphere $\widehat{\C}$ take a subsequence with
$\alpha_j$ tending weakly to $\gamma_j$ for $j=1,2$.
The open-set inequality for weak convergence applied to
\eqref{eq:balls} shows that $\gamma_j$ has no mass at infinity or at
any finite point. In particular both limits are nonatomic.

\subsection{Conditional measures}
For either random law $\nu$ in Lemma~\ref{lem:var} and every continuous
function $f$ on the sphere we claim
\begin{equation}\label{eq:weak}
 \E\left|\int f\dd (U_j)_*\nu-\int f\dd\gamma_j\right|\longrightarrow0 .
\end{equation}
To see this, carry the original square partitions through $U_j$.
The level variable is translated by a constant, so its Lebesgue
measure is unchanged. Average over the grids and a unit interval
of normalized levels $[-\log\varepsilon,-\log\varepsilon+1]$.
The square sides lie between $\varepsilon/(2e)$ and $\varepsilon$.
At most $M=M(R,\varepsilon)$ squares meet the disk of radius $R$.
Their mass discrepancies are unchanged in absolute value when a giant
is replaced by its complement. For the transformed occurrences with
$a_C>\tau$ the mean sum of absolute discrepancies is at most
$\sqrt{M B_v}$ by Cauchy--Schwarz. For the others it is $O(M\tau)$
by $\E\nu\ll\alpha$. Approximating $f$ by one value on each of these
squares costs at most twice its modulus of continuity at
$\sqrt2\varepsilon$ in the chordal metric. The omitted squares cost
$O(\|f\|_\infty\alpha_j\{|z|>R\})$ in mean. Let the sequence tend to
infinity, then $R\to\infty$ and $\varepsilon\downarrow0$. This proves
\eqref{eq:weak} by \eqref{eq:balls}.

\subsection{Degeneration at a target}
For $(x,y)$ sampled from $q$, with fibre $e$, take a weak limit of
\[
 \bigl(U_1(x),U_2(x),U_1(y),U_2(y),(U_1)_*\mu_e,(U_2)_*\mu_e\bigr).
\]
This is possible by compactness of the sphere and its probability
space with the weak topology. Denote the limiting coordinates by
$(a,b,a',b',\gamma_1,\gamma_2)$. The last two are deterministic by
\eqref{eq:weak}, applied to a countable family of continuous tests
determining probability measures. For each $j$ the pair of coordinates
in that projection has law dominated by a constant times
$\gamma_j\otimes\gamma_j$ by \eqref{eq:dom}, testing with nonnegative
continuous functions. Thus all four coordinates are finite almost
surely, $a\ne a'$ and $b\ne b'$, and $a'$ belongs to the support of
$\gamma_1$ almost surely.

Moreover $a$ has law $\gamma_1$ independently of the pair $(a',b')$.
Indeed for continuous $f,g$ the difference between
$\E_q f(U_1(x))g(U_1(y),U_2(y))$ and
$(\int f\dd\gamma_1)\E_{q_Y}g(U_1(y),U_2(y))$ is bounded in absolute
value by $\|g\|_\infty$ times the expression in \eqref{eq:weak} for
$\rho_y$. Such product tests give the assertion.

On every prelimit fibre the normalized coordinate product is constant.
Evaluating it at $y$ gives the map relating its two projected measures.
In the limit this reads
\begin{equation}\label{eq:mob}
 \gamma_2=\Phi_*\gamma_1,\qquad
 \Phi(z)=b+\frac{(a'-a)(b'-b)}{z-a}
 \quad\text{almost surely}.
\end{equation}
Indeed the determinant of the matrix representing this map is
$-(a'-a)(b'-b)\ne0$. On the open set of such finite quadruples the
maps vary continuously on the sphere, locally uniformly in the
parameters. Their action on probability measures is therefore
continuous for weak convergence. Failure of the relation on that open
set is open and had probability zero before taking the limit.

Fix a typical target $(a',b')$ using a regular conditional law.
By independence the conditional law of $a$ is $\gamma_1$.
Since $a'$ belongs to its support and has no atom, we can choose
realizations $(a_l,b_l)$ satisfying \eqref{eq:mob} with
$0<|a_l-a'|<1/l$. Pass to a subsequence with $b_l\to b_\infty$
on the sphere. For every fixed $z\ne a'$,
\[
 \Phi_l(z)=b_l\left(1-\frac{a'-a_l}{z-a_l}\right)
                +b'\frac{a'-a_l}{z-a_l}\longrightarrow b_\infty .
\]
This holds also when $b_\infty=\infty$, since the coefficient of $b_l$
tends to one. Bounded convergence for continuous spherical tests shows
that $\gamma_2$ is the point mass at $b_\infty$, a contradiction.

This rules out the bounded subsequence. Every sequence of nonnegative
$W$ has a bounded subsequence or one tending to infinity.
Theorem~\ref{thm:weighted} follows, completing the proof of
Theorems~\ref{thm:main} and~\ref{thm:rec}. \hfill$\square$

\section{A complementary incidence estimate}\label{sec:geom}
For small ranks, the lower bound on the defect leaves open how the
realized counts can be distributed. We return to the notation of
Section~\ref{sec:intro}. The results in this section and the next are
independent of Theorem~\ref{thm:weighted}.

\begin{theorem}\label{thm:tail}
Let $X\subset\R^2$ be any set of at most $n$ points. For every integer
$r\ge1$, put $M_X(r)=|\{x\in X:R_P(x)\le r\}|$. Then
\begin{equation}\label{eq:tail}
 M_X(r)\ll 1+\frac{r^2}{n}
       +\frac{r^4}{n^{5/2}}\sqrt{\log(2+r^2/n)} .
\end{equation}
The implicit constant is absolute. The sets $X$ and $P$ may overlap.
\end{theorem}
\begin{corollary}\label{cor:def}
There is an absolute $c>0$ such that, for every sufficiently large $n$,
\[
 g(n)\le n-1-c\,\frac{n^{5/6}}{(\log(2n))^{1/6}} .
\]
\end{corollary}

\subhead{Method}
We adapt Wan's argument for isosceles triples \cite[Sections 3--5]{W}.
We retain only the $m$ centres with at most $r$ radii and draw arcs
on all their circles at once. The multiplicity threshold is of order
$mn/r^2$, while the partition degree is of order $n/r$. Keeping these
scales separate lets us estimate the number of exceptional centres.
We combine the arc counting of \cite[Section 3]{Math} with the restricted
bisector estimate of Lund and Petridis \cite{LP} inside each cell.
The proof below is independent of the final isosceles-triple bound in \cite{W}.

\subsection{Circles with a prescribed set of centres}
Suppose the bound in Theorem~\ref{thm:tail} fails. Write $A=\{x\in X:R_P(x)\le r\}$,
$m=|A|$ and $L=\log(2+r^2/n)$. There is a sequence on which
\begin{equation}\label{eq:seq}
 \frac{1}{m}+\frac{r^2}{mn}
    +\frac{r^4\sqrt L}{mn^{5/2}}\longrightarrow0 .
\end{equation}
In particular $n\ge m\to\infty$, $r/n\to0$ and $K=mn/r^2\to\infty$.
Fix any two distinct centres in $A$. For each one, at most $r$ concentric
circles cover $P$ except possibly the centre itself. Circles with different centres intersect in
at most two sites, whence $n-2\le 2r^2$. Also, any circle contains at most
$2r+1$ sites, by using a centre from $A$ different from its own.

\subhead{Drawing the arcs}
The positive radii from $A$ to $P$ give at most $mr$ distinct circles with
between $m(n-1)$ and $mn$ point--circle incidences. On each circle with at
least three sites, take the closed arcs joining successive sites of $P$ in
counterclockwise order, including the last to the first. This gives
$F=mn-O(mr+m)=(1-o(1))mn$ arc occurrences. We keep these original cyclic
orders throughout. For the perpendicular bisector $\ell$ of a chord,
put $k_\ell=|A\cap\ell|$. The chord occurs at most $k_\ell$ times, since
each centre on $\ell$ defines at most one circle through the endpoints and
the circle has at least three sites.

\subhead{Small multiplicities}
Fix a small $\eta>0$ and put $U=\eta K$, eventually at least two.
Arcs with $k_\ell<U$ form a loopless multigraph on $P$ of multiplicity
at most $U$. There are $O(m^2r^2)$ crossings. Indeed, arc interiors avoid
the vertices, arcs of the same circle have disjoint interiors, and distinct
circles meet at most twice. At multiple intersections away from the vertices,
a perturbation in disjoint small discs costs at most one crossing per pair
of passing arcs at each intersection. At vertices the incident ends can
be separated without interior crossings. Sz\'ekely's multigraph crossing lemma
\cite[Lemma 2.2]{PT} bounds the number of these arcs by
\[
 O\bigl(Un+(Un^2m^2r^2)^{1/3}\bigr)
       \ll (\eta+\eta^{1/3})mn ,
\]
using $n\le 2r^2+2$. Fix $\eta$ so this loss is at most $mn/20$.

\subhead{Lines with many centres}
For $s\ge2$ the Szemer\'edi--Trotter theorem \cite[Theorem 1.1]{KMS}
gives $\#\{\ell:k_\ell\ge s\}\ll m^2/s^3+m/s$. Thus only $O(\sqrt m)$
lines have $k_\ell>\sqrt m$ and a second application bounds their total
incidences with $A$ by $O(m)$. Each circle gives at most two arcs for one
bisector, since the endpoints lie on opposite sides of the bisector.
Each such arc meets the bisector in its interior. These interiors are disjoint,
and the circle intersects the bisector in only two points.
Consequently these lines cost $O(mr)=o(mn)$ arcs. For the remaining range
$\mathcal L=\{\ell:U\le k_\ell\le\sqrt m\}$ we have
\begin{equation}\label{eq:rich}
 \sum_{\ell\in\mathcal L}k_\ell^2\ll m^2/U .
\end{equation}
Indeed, a dyadic block $s\le k_\ell<2s$ with $s\le\sqrt m$ contributes
$O(m^2/s+ms)=O(m^2/s)$. An empty range contributes zero.

\subsection{Localization and restricted bisector energy}
Choose a fixed small $\gamma>0$ and put $D=\lfloor\gamma n/r\rfloor$.
This tends to infinity. By polynomial partitioning \cite[Theorem 2.6]{KMS}
there is a nonzero polynomial $f$ of degree at most $D$ for which every
connected component $\Omega_i$ of $\R^2\setminus Z(f)$ contains
$n_i=|P_i|\ll n/D^2$ sites, where $P_i=P\cap\Omega_i$.
Here one takes the partition parameter to be a sufficiently small absolute
multiple of $D^2$. In particular $\sum_i n_i\le n$.

Remove arcs meeting $Z(f)$, even at an endpoint. A circle not contained
in $Z(f)$ meets it in at most $2D$ points by B\'ezout's theorem, each on
at most two arcs of that circle. At most $D/2$ circles are contained in
$Z(f)$, since each contributes a distinct irreducible quadratic factor.
By the $2r+1$ bound these removals cost at most
\[
 4Dmr+(D/2)(2r+1)\le 4\gamma mn+O(\gamma n).
\]
Fix $\gamma$ small enough that this is at most $mn/20$ for large $n$.
Every surviving arc, including its endpoints, belongs to one open cell.

\subhead{Chords outside rich lines and circles}
In each nonempty cell let $T_i=\lceil3\sqrt{n_i}\rceil$.
Call a line or circle a \emph{carrier} in this cell if it contains more
than $T_i$ points of $P_i$. An unordered pair of distinct sites in $P_i$
is \emph{free} if no carrier contains both. Let $u_i(\ell)$ count free
pairs with perpendicular bisector $\ell$. By Lund and Petridis
\cite[Theorem 17]{LP},
\[
 \sum_\ell u_i(\ell)^2
 \ll T_i n_i^2+n_i^{5/2}\sqrt{\log(2n_i)}
 \ll_\gamma n_i^{5/2}\sqrt L .
\]
Their bound requires only the first ordered pair to be free, so it
also bounds the sum used here. The last step follows from
$n_i\ll_\gamma r^2/n$. For $n_i=1$ the left side is zero.

If $u_i(\ell)>0$, the two sites are on opposite sides of $\ell$, so the
connected cell meets $\ell$. No convexity of the cell is needed.
A line contained in $Z(f)$ meets no cell.
Otherwise the restriction of $f$ to the line has at most $D$ roots,
and hence the line meets at most $D+1$ cells. Cauchy--Schwarz gives
\begin{equation}\label{eq:energy}
 \sum_\ell\Bigl(\sum_i u_i(\ell)\Bigr)^2
 \le (D+1)\sum_{i,\ell} u_i(\ell)^2
 \ll_\gamma \frac{n^{5/2}\sqrt L}{D^2},
\end{equation}
since $\sum_i n_i^{5/2}\le n(\max_i n_i)^{3/2}\ll n^{5/2}/D^3$.

Let $G$ count surviving arcs with free chords. The multiplicity bound,
\eqref{eq:rich} and \eqref{eq:energy} yield
\[
 G\le\sum_{\ell\in\mathcal L} k_\ell\sum_i u_i(\ell)
    \ll_\gamma\frac{m n^{5/4}L^{1/4}}{D\sqrt U},
 \qquad
 \frac{G}{mn}\ll_{\eta,\gamma}
 \left(\frac{r^4\sqrt L}{mn^{5/2}}\right)^{1/2}=o(1).
\]
Here $D\asymp_\gamma n/r$ and $U=\eta mn/r^2$. The last limit follows
from \eqref{eq:seq}. The two losses bounded by $mn/20$ each, together with
$O(mr)+G=o(mn)$ further losses, leave more than $3F/4$ original arc
positions whose endpoints lie on a common carrier in their cell.

\subsection{Adjacent arcs and missing values}
Assign one witnessing carrier to each of these surviving positions.
More than $F/2$ pairs of cyclically adjacent positions have both
carriers assigned, since each unassigned position spoils at most two
pairs. The two arcs of such a pair lie in the same cell, as they share
a site outside $Z(f)$.

In cell $i$ let $b_i$ be the number of carriers and
$J_i=\sum_C|P_i\cap C|$ their total incidence count. If $d_q$ counts the
carriers through $q\in P_i$, then distinct carriers meet at most twice, so
\[
 J_i^2\le n_i\sum_{q\in P_i}d_q^2
 \le n_i(J_i+2b_i^2)\le n_iJ_i+\tfrac29 J_i^2 .
\]
Here $b_i\le J_i/(3\sqrt{n_i})$, and hence $J_i\le 9n_i/7$.

For two distinct assigned carriers $C,C'$, the middle site of the
consecutive triple lies in $C\cap C'$, giving at most two choices.
The outer sites have at most $|P_i\cap C|\,|P_i\cap C'|$ ordered choices.
A triple from the drawing consists of three distinct noncollinear sites.
It determines its circle and its position in the fixed cyclic order.
If both carriers coincide, the common carrier contains all three sites,
so it is the original circle. Such positions contribute at most $J_i$.
Consequently
\[
 \frac{F}{2}\le \sum_i(2J_i^2+J_i)
      \ll n^2/D^2+n\ll_\gamma r^2+n=o(mn).
\]
This contradicts $F\sim mn$ and proves Theorem~\ref{thm:tail}. \hfill$\square$

\subhead{Proof of Corollary~\ref{cor:def}}
Take $X=P$ and $r=\lfloor a n^{5/6}(\log(2n))^{-1/6}\rfloor$ for a fixed
small $a>0$. Dividing \eqref{eq:tail} by $r$ gives
$M_P(r)/r\ll 1/r+r/n+a^3$. First choose $a$ small and then $n$ large
so that $M_P(r)\le r/2$. At most $M_P(r)$ different counts in
$\{1,\ldots,r\}$ occur. Thus $n-1-d(P)\ge r/2$ uniformly in $P$.
Taking the minimum over all $P$ proves the assertion. \hfill$\square$

\section{The first distinct counts}\label{sec:sharp}
Let $s_m(P)$ be the $m$th smallest member of $\mathcal S(P)$, with
$s_m(P)=+\infty$ if $d(P)<m$. We distinguish this rank from $R_{(m)}$,
which counts repeated values separately. Write
\[
 A_m(n)=\min_{|P|=n} R_{(m)},\qquad
 B_m(n)=\min_{|P|=n} s_m(P).
\]
Mathialagan \cite[Theorem 3.6 in the arXiv version]{Math} proved a
lower bound of order $\sqrt{mn}$ for the largest count from $m$ pins
to $n$ sites when $2\le m\le n^{1/3}$. Here the same lower bound follows
in a wider range from \eqref{eq:tail}. In the other direction we modify
the circle grid of Elekes \cite{Elekes,Math} to prescribe distinct counts.

\begin{theorem}\label{thm:sharp}
Uniformly for all sufficiently large $n$ and $2\le m\le\sqrt{n/\log(2n)}$,
\[
 \sqrt{mn}\ll A_m(n)\le B_m(n)\ll\sqrt{mn}.
\]
\end{theorem}
\begin{proof}
Suppose $m$ pins see at most $r$ distances each. For
$r\le c\sqrt{mn}$ with $0<c\le1$, \eqref{eq:tail} gives
\[
 m\le C\bigl(1+c^2m+c^4m^2\sqrt{\log(2n)/n}\bigr)
       \le C\bigl(1+(c^2+c^4)m\bigr)
\]
after increasing $C$ if necessary. Choosing $c$ small excludes
$m>2C$. For the remaining bounded $m\ge2$, the inequality
$n-2\le2r^2$ suffices after a further decrease of $c$.
Clearly $R_{(m)}\le s_m(P)$ whenever the latter is finite.

For the upper bound choose the $m$ pins $(i,0)$, $1\le i\le m$.
Set
\[
 b=\lceil\sqrt{n/m}\rceil,\qquad n-m=bt+s,\qquad
 0\le s<b,\qquad H=10n^2 .
\]
In the stated range $b\ge3$ and $t\ge m$ for large $n$.
For $0\le x<b$ and $1\le j\le t$ insert the points
\[
 \left(\frac x2,\sqrt{H+j-\frac{x^2}{4}}\right).
\]
Include also $j=t+1$ for the columns $1\le x\le s$.
All points are distinct and there are exactly $n$ of them including the pins.

The squared distances from pin $i$ to the added sites are
$H+i^2+j-ix$. For the full columns, the intervals of $j-ix$ join
without gaps because $i\le t$. Their union runs from $1-i(b-1)$ to
$t$, and the extra sites add no new value. The inter-pin distances
are smaller than all these distances. Thus the exact count is
\begin{equation}\label{eq:grid}
 R_P((i,0))=t+(b-1)i+\max(i-1,m-i).
\end{equation}
It increases by at least $b-2$ at each step, and its largest value
is at most $t+bm\ll\sqrt{mn}$. This supplies $m$ distinct values
below the required bound.
\end{proof}

\begin{corollary}\label{cor:second}
For every $n\ge3$ the least possible second distinct count is
\[
 B_2(n)=\min\{r\in\mathbb Z:r\ge2,\ 2r(r-1)\ge n-2\}.
\]
\end{corollary}
\begin{proof}
If two pins have different counts at most $r$, the other points are
covered by the intersections of at most $r$ circles about one pin
with at most $r-1$ about the other. This proves necessity.
Take two pins a unit apart. At one choose $r$ distinct radii and at
the other $r-1$, always including $1$, all in $[1,11/10]$. Every
pair of circles from opposite families meets in two points, and different
pairs give disjoint intersections. Neither pin is an intersection.
Choose $r-1$ intersections covering every nonunit radius in both
families, pairing the remaining nonunit radius of the first family
with $1$. The unit radii are already witnessed by the pins. For the
minimal $r$ in the statement $r-1\le n-2$ by minimality when $r>2$,
and directly for $r=2$. Fill the remaining places from the unused
intersections. The two counts are $r$ and $r-1$.
\end{proof}

\section{What remains undetermined}
Theorem~\ref{thm:main} and the construction in \cite{G} give
\[
 \log\frac{n}{h(n)+1}\longrightarrow\infty,\qquad
 \log\frac{n}{h(n)+1}\ll\frac{\log n}{\log\log n}.
\]
In particular no fixed power $n^\theta$ with $\theta<1$ can serve
as an upper bound for $h(n)$. The construction in
Theorem~\ref{thm:sharp} realizes $m$ distinct small counts but gives
no corresponding control of the rest of the spectrum.
A matching construction for \eqref{eq:main} on the logarithmic scale
would require a lower bound of order $\log n/\log\log n$ for the
displayed logarithm along all sufficiently large sizes. Whether that
is the correct scale remains open in this argument.

\section*{Acknowledgements and use of AI}
The weighted argument builds on the proof of the weak pinned planar
distance theorem by OpenAI \cite{OAI}. The geometric argument uses
Wan's approach \cite{W} to consecutive arcs. ChatGPT (OpenAI) assisted
with the literature search, developed the proposed extensions and
proofs, and drafted and revised this manuscript. The Lean verification
in \cite{R} concerns the earlier construction for problem 653.


\begingroup\small
\begin{thebibliography}{99}
\raggedright
\setlength\itemsep{3pt}
\setlength\parskip{0pt}
\bibitem{B} I. O. Bado, \emph{A Katz--Tardos upgrade for planar distance-count spectra},
5 September 2026. \doi{10.13140/RG.2.2.24723.85285}.
\bibitem{Bloom} T. F. Bloom, \href{https://www.erdosproblems.com/653}{\emph{Erd\H{o}s problem 653}}, Erd\H{o}s Problems.
\bibitem{Elekes} G. Elekes, \emph{Circle grids and bipartite graphs of distances}, Combinatorica \textbf{15} (1995), 167--174.
\bibitem{G} gus, \href{https://conjectures.io/results/257ce6dd-e3e5-4169-9d7e-2811092977ca/solution}{\emph{Erd\H{o}s problem 653}, Lean proof}, Conjectures.io, September 2026.
\bibitem{KMS} H. Kaplan, J. Matou\v{s}ek and M. Sharir, \emph{Simple proofs of classical theorems in discrete geometry via the Guth--Katz polynomial partitioning technique}, Discrete Comput. Geom. \textbf{48} (2012), 499--517. \href{https://arxiv.org/pdf/1102.5391}{arXiv:1102.5391}.
\bibitem{RCF} S. Kuhlmann, \href{https://www.math.uni-konstanz.de/algebra/WS0910/Notes09.pdf}{\emph{Real Algebraic Geometry}, lecture 9}, 2009, Theorems 3.1 and 4.1.
\bibitem{LP} B. Lund and G. Petridis, \emph{Bisectors and pinned distances}, Discrete Comput. Geom. \textbf{64} (2020), 995--1012. \href{https://arxiv.org/pdf/1810.00765}{arXiv:1810.00765}, Theorem 17.
\bibitem{Math} S. Mathialagan, \emph{On bipartite distinct distances in the plane}, Electron. J. Combin. \textbf{28} (2021), P4.33. \href{https://arxiv.org/pdf/1912.01883}{arXiv:1912.01883}.
\bibitem{Milne} J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/ANTc.pdf}{\emph{Algebraic Number Theory}}, version 3.08, 2020, Theorem 7.15 and Lemma 8.6.
\bibitem{OAI} OpenAI, \href{https://github.com/openai/math/tree/main/preprints/The-weak-pinned-planar-distance-theorem-September-23-2026}{\emph{The weak pinned planar distance theorem}}, preprint, 23 September 2026, Sections 2--7.
\bibitem{PT} J. Pach and G. Tardos, \href{https://www.renyi.hu/~tardos/isosceles.pdf}{\emph{Isosceles triangles determined by a planar point set}}, Graphs Combin. \textbf{18} (2002), 769--779.
\bibitem{R} Plasma AI, \href{https://erdosproblems.ai/wiki/problems/distance_problems/E0653/claims/2026_09_15_gus}{\emph{Statement review for problem 653}} and
\href{https://erdosproblems.ai/wiki/library/number_theory/conjectures_io_2026_lean_solutions_erdos_problems/evidence/verify/receipt_e0653_257ce6dd}{kernel replay record 257ce6dd}, 2026.
\bibitem{W} W. Wan, \emph{An improved upper bound for isosceles triples in planar point sets}, preprint, 10 December 2026. \doi{10.5281/zenodo.25069036}. \href{https://github.com/Wewan123/Erdos_1087_Publication}{Source}.
\bibitem{Z} R. Zeraoulia, \href{https://zenodo.org/records/21858673}{\emph{Centered-circle incidence bounds for planar distance-count spectra}}, Zenodo, 2026.
\end{thebibliography}
\endgroup
\end{document}